\documentclass[11pt,a4paper]{article}
\usepackage[margin=28mm,top=26mm,bottom=27mm,headheight=15pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs,booktabs,xcolor,fancyhdr,microtype}
\definecolor{sea}{HTML}{00685F}
\usepackage[colorlinks,allcolors=sea,pdfauthor={Zhongpai Gao},pdftitle={CM intersections and stable recovery of Hecke-Maass eigenvalues}]{hyperref}
\newtheorem{main}{Theorem}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{prop}[lemma]{Proposition}
\newtheorem{cor}[lemma]{Corollary}
\numberwithin{equation}{section}
\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathbb F}
\newcommand{\OO}{\mathcal O}
\newcommand{\C}{\mathbb C}
\newcommand{\HH}{\mathbb H}
\newcommand{\EE}{\mathbb E}
\newcommand{\N}{\mathrm N}
\newcommand{\eps}{\varepsilon}
\newcommand{\one}{\mathbf1}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\re}{\operatorname{Re}}
\newcommand{\im}{\operatorname{Im}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\Aut}{\operatorname{Aut}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\Ecal}{\mathcal E}
\newcommand{\Acal}{\mathcal A}
\newcommand{\Tcal}{\mathcal T}
\newcommand{\Hcal}{\mathcal H}
\newcommand{\jj}{\mathsf j}
\newcommand{\ls}{\ll_{\!*}}
\newcommand{\vphi}{\varphi}
\newcommand{\wh}{\widehat}
\title{\bfseries CM intersections and stable recovery\\of Hecke--Maass eigenvalues}
\author{Zhongpai Gao}
\date{}
\begin{document}
\maketitle
\begin{abstract}
Fix a level-one Hecke--Maass cusp form of either parity. We recover its
Hecke eigenvalues from two fixed CM points in $\Q(\sqrt{-7})$ and an
approximate initial segment of the eigenvalues. The arithmetic data
are signed intersections of full Hecke correspondences with the two
points. Away from a fixed set of primes we evaluate them, up to a
divisor-sized error, by a binary norm and a logarithmic divisor sum.
For input of length $R$ and root mean square error $\eta$ on every
initial segment, a polynomial of degree five followed by one division
gives error $O_\eps(R^\eps(R^{-3/4}+\eta^3))$ on every segment of
polynomial length, provided $\eta$ decays by a fixed power of $R$.
A degree-four version has nonnegative spectral weight and error
$O_\eps(R^\eps(R^{-5/8}+\eta^2))$.
Iteration permits a fixed finite initial table depending on the form.
The price is a growing table of intersection numbers. The estimates
control the recovery error and leave cancellation in signed prime sums open.
\end{abstract}

\section{From two points to a sequence}\label{intro}

Can a short, noisy list of Hecke eigenvalues be extended while reducing
its error? We use the intersection of a degree-zero divisor on the
modular curve with its Hecke translates. The divisor is the difference
of two CM points. Their choice matters even at level one. Averaging an
odd form over a conjugation-invariant set of points can erase it
altogether.

Let $f$ be a fixed real weight-zero Hecke--Maass cusp eigenfunction on
$\mathcal X=\mathrm{PSL}_2(\Z)\backslash\HH$, normalized to have norm one
for $\dd\mu=dx\dd y/y^2$. Write $\Lambda_f$ for its positive Laplace
eigenvalue and $\lambda_f(n)$ for the unitary Hecke eigenvalues,
with $\lambda_f(1)=1$. Put
\[
 K=\Q(\delta),\qquad \delta=\sqrt{-7},\qquad
 \OO=\Z[\omega],\qquad \omega=(1+\delta)/2,\qquad \im\delta>0 .
\]
Take two points $x_i$ of orders $\OO_{F_i}=\Z+F_i\OO$ in $K$,
where $i\in\{+,-\}$. We require that
\begin{itemize}
\item both conductors are supported on split primes, and $F_-/F_+$
is an integer with at least two distinct prime divisors,
\item $f(x_+)\ne f(x_-)$ at the chosen complex embedding.
\end{itemize}
Such pairs exist by Lemma~\ref{sources}. Fix the points throughout.
Put $e_+=1$, $e_-=-1$, $D=14F_+F_-$ and call an index good if it
is coprime to $D$.

\subsection{The intersection data}
Let $\Hcal_q x$ be the multiset of quotients of an elliptic curve $x$
by all subgroups of order $q$, one copy per subgroup. It includes
noncyclic kernels. The normalized averaging operator is
$H_q v(x)=q^{-1/2}\sum_{y\in\Hcal_q x}v(y)$.
Write $\jj$ for the modular invariant, normalized by
$\jj(i)=1728$, and $L=K(\jj(x_+),\jj(x_-))$. Define
\begin{align}
 U_{ij}(q)&=[Z^{c_{ij}(q)}]\prod_{y\in\Hcal_q x_i}
        \big(Z+\jj(x_j)-\jj(y)\big),\qquad
 c_{ij}(q)=\#\{y\in\Hcal_q x_i:y=x_j\},\label{leading}\\
 I_{ij}(q)&=\frac{1}{[L:\Q]}\log|\N_{L/\Q}U_{ij}(q)|,\qquad
 I(q)=\sum_{i,j}e_i e_j I_{ij}(q).\label{I}
\end{align}
We take the first nonzero coefficient at $Z=0$. Thus a generic
coincidence is omitted with its full multiplicity. The polynomial
in \eqref{leading} lies in $\OO_L[Z]$ by CM integrality and Galois
invariance. It can be evaluated using the monic cyclic modular
polynomials at indices $q/c^2$ for all $c^2\mid q$, including the
identity at index one. Indeed one first divides out the largest
subgroup of the form $x_i[c]$. The norm averages over the
\emph{same} embedding on both points.

We will use either of two tables,
\begin{equation}\label{table}
 b(q)=\frac{I(q)}{\sqrt q}\quad\text{or}\quad
 b(q)=\begin{cases}B(q)/\sqrt q &(q,D)=1,\\
                    I(q)/\sqrt q &(q,D)>1 ,
       \end{cases}
\end{equation}
where the explicit sum $B$ in \eqref{B} uses only integers and their
logarithms, with fixed local data. To recover good indices with the
second table one never needs $I$.

\subsection{The recovery rule}
Fix a nonnegative nonzero $u\in C_c^\infty((1/2,1))$. Let $g(n)$ be
real input on good indices through the integer $R$. Choose one row
of the following table, let $S=\lfloor R^\gamma\rfloor$, and write
$N=R^k S^2$, $Y=XN$.
\begin{center}
\begin{tabular}{@{}ccccc@{}}
\toprule
$k$ & $\gamma$ & Degree in $g$ & $Y$ at $R=\lceil X^{1/(2\gamma)}\rceil$ & Spectral weight\\
\midrule
2 & $5/8$ & 4 & $\asymp X^{18/5}$ & nonnegative\\
3 & $3/4$ & 5 & $\asymp X^4$ & signed\\
4 & $3/4$ & 6 & $\asymp X^{14/3}$ & nonnegative\\
\bottomrule
\end{tabular}
\end{center}
For $V=R,S$ use
\begin{equation}\label{beta}
 \beta_V(n)=V^{-1}u(n/V)g(n)\quad ((n,D)=1),\qquad
 \Acal_V=\sum_n\beta_V(n)H_n ,
\end{equation}
setting $\beta_V$ to zero off the stated input. The following
multiplication and real arithmetic suffice for the output.
\begin{align}
 H_a H_b&=\sum_{d\mid(a,b)}H_{ab/d^2},&
 \Acal_R^k\Acal_S^2&=\sum_{m\le N}\alpha_m H_m,\label{expand}\\
 P_g(n)&=\sum_{m\le N}\alpha_m\sum_{d\mid(m,n)} b(mn/d^2),&
 \Tcal g(n)&=P_g(n)/P_g(1)\quad(1\le n\le X).\label{output}
\end{align}
We suppress $R,k,b$ in $\Tcal$. Degrees in the table refer to $P_g$.
When the input and output ranges overlap all divisors in the last
sum still occur. The largest index queried is at most $Y$.

Define two norms by
\[
 \|v\|_{[X]}=\sup_{1\le V\le X}
 \left(V^{-1}\sum_{n\le V}|v(n)|^2\right)^{1/2},\qquad
 \|v\|_{[X],D}=\|v\,\one_{(\cdot,D)=1}\|_{[X]} .
\]
In the second expression extend by zero on excluded indices.
Set $\theta=7/64$.

\begin{main}[Stable recovery]\label{stable}
Fix $C,\omega_0>0$. Let $1\le X\le R^C$ and
$\eta=\|g-\lambda_f\|_{[R],D}\le R^{-\omega_0}$. For either choice in
\eqref{table}, uniformly in these inputs, $-P_g(1)\asymp1$ once
$R$ is sufficiently large. For every $\eps>0$,
\begin{equation}\label{error}
 \|\Tcal g-\lambda_f\|_{[X]}+
 \max_{1\le n\le X}n^{-\theta}|\Tcal g(n)-\lambda_f(n)|
 \ll_\eps R^\eps\big(R^{-\gamma}+\eta^k\big).
\end{equation}
The implied constants and thresholds may depend on $f$, the points,
$u,C,\omega_0$ and $\eps$.
\end{main}

In particular, the squared error for exact input in the middle row is
$\ll_\eps XR^{-3/2+\eps}$. Taking $R=\lceil X^{2/3}\rceil$ gives a
total squared error $\ll_\eps X^\eps$ through $X$ using indices
through $O(X^4)$ in the arithmetic table. For sufficiently large
$X$ the whole prime interval $(X/2,X]$ lies beyond this input and
uses only good indices. Neither the Laplace eigenvalue nor the two
values of $f$ enter \eqref{beta}--\eqref{output}.

The first row uses two bounds for the short average, one from its
individual spectral multipliers and one from the spacing of its
CM images. The middle row uses one more long factor and achieves
a higher power of the noise. The last row keeps that precision
with nonnegative spectral multipliers. In all three cases division
by the actual value at one removes the change in the amplitude of
$f$ caused by the input errors.

\subsection{Relation to earlier work}

The Hecke algebra in \eqref{expand} is classical. In particular,
Seymour-Howell \cite[\S\S2.1--2.3]{SH} contracts a Hecke trace against
coefficients from a generalized eigenvalue problem, retaining the last
divisor sum in \eqref{output}, and uses the value at one to determine
the amplitude. His method gives numerical certification in a separated
spectral interval. Effective multiplicity one asks how many coefficients
distinguish two forms under bounds on the forms themselves
\cite{Brumley,JL}. Our parameter $R$ measures input length for a
\emph{fixed} form. We give no uniform procedure to identify the form,
locate its eigenvalue or supply the initial table.

The arithmetic restriction on $b$ is central here. A trace with a
freely chosen, rapidly decreasing spectral weight would suppress high
parameters at the outset. For \eqref{I} the spectral weight contains
only an inverse Laplace eigenvalue times squared CM evaluations. We
derive \eqref{error} for this weight and its explicit arithmetic
approximation. No assumption about simplicity of the Laplace spectrum
is needed.

Local intersection lengths, norm equations and corrections for common
support are basic to Gross and Zagier \cite[Chs.~II--III]{GZ}.
In particular their Chapter~III treats conjugate Heegner points and
places dividing the Hecke degree. For pairs of CM points in the same
field, Li \cite[Theorem~3.8 and Proposition~3.10]{Li} evaluates
a joint orbit of Hecke translates of a Green function, with an additive
convolution of theta and Eisenstein coefficients, away from its divisor.
Li, Yang and Ye \cite[Lemma~3.5 and Theorem~4.1]{LYY} give a related
class action and local calculations for Weber functions. For
regularized evaluations on the divisor see Schofer \cite[Theorem~1.1]{Schofer}
and Bruinier, Ehlen and Yang \cite[\S\S4--6]{BEY}.

We work out a scalar formula for a prescribed pair of split-supported
orders, using one simultaneous local test and the convention
\eqref{leading} for all returns. This isolates the quantities needed
for recovery, including their dependence on repeated primes.
Section~\ref{binary} states the formula. Sections~\ref{green}--\ref{ratio}
prove Theorem~\ref{stable} directly for $I$ and show how much error it
allows in $I$. Sections~\ref{counts}--\ref{ordinary} prove the arithmetic
formula independently. Section~\ref{iteration} gives iteration and
the cost of the binary norm table.

\section{Evaluating the intersections}\label{binary}

\subsection{Choosing and recording the CM points}
The field $K$ has class number one by the Minkowski bound, and
$\OO^\times=\{\pm1\}$. We use the conventional correspondence between
CM elliptic curves and proper lattice classes \cite[Chs.~II--III]{Cox}.
The reference curve $E_0=\C/\OO$ has $\jj(E_0)=-3375$.

\begin{lemma}\label{sources}
There are points as in Section~\ref{intro}, even for any fixed finite
list of forms simultaneously. Each source has a presentation
$x_i=\C/\Lambda_i$ with
\begin{equation}\label{lat}
 \OO\subset\Lambda_i\subset F_i^{-1}\OO,\qquad
 [\Lambda_i:\OO]=F_i,\qquad \Lambda_i/\OO\ \text{cyclic}.
\end{equation}
\end{lemma}

\begin{proof}
For a split prime $p$ the orbit of $\omega$ under
$\mathrm{SL}_2(\Z[1/p])$ is dense in $\HH$. Indeed the closure of
the group contains both real one-parameter unipotent subgroups.
Each lattice in this orbit is homothetic to one agreeing with $\OO$
away from $p$, hence has conductor a power of $p$. Real analyticity
allows a choice of $x_+$ where every form in the list is nonzero.
Take the lattice of $x_-$ to be $\OO_{F_-}$, represented by
$F_-\omega$, with $F_-$ an arbitrarily large multiple of $F_+pp'$
supported on $p$ and another split prime $p'$. Cusp decay gives
separation.

For any source lattice $J$, scale so that $\OO J=\OO$. Locally
$J_r$ contains a unit of $\OO_r=\OO\otimes\Z_r$. In the split
case its reduction projects onto both factors, hence contains a
vector nonzero in both. In the field case use a generator of least
valuation. Dividing by a unit gives a lattice between $\Z_r$ and
$\OO_r$, necessarily $\Z_r+r^a\OO_r$ by the basis $1,\omega$.
Its multiplier order forces $a=v_r(F_i)$. Thus $J$ has index
$F_i$ in $\OO$ and $\Lambda_i=F_i^{-1}J$ satisfies \eqref{lat}.
\end{proof}

Write $\phi_i:E_0\to x_i$ for the quotient in \eqref{lat}. Composing
a degree-$q$ map with $\phi_i$ on the right and $\phi_j^\vee$ on
the left injects it into the elements of $\OO$ of norm $F_iF_j q$.
All our characteristic-zero targets have two automorphisms. Therefore,
writing $\tau$ for the divisor function, for \emph{every} $q$ we have
\begin{equation}\label{generic}
 2c_{ij}(q)=\#\Hom_q(x_i,x_j)\le 2\tau(F_iF_jq)\ll\tau(q).
\end{equation}

\subsection{The local test}
Set $M=(F_+F_-)^2$. At $r\mid M$ identify $\OO_r$ with
$\Z_r\oplus\Z_r$, with the bar interchanging the factors, and put
$\Lambda_{i,r}=\Lambda_i\otimes\Z_r$. For $A\in\OO$ and $h\ge1$
define $W_{ij}(A,h)$ as follows.
\begin{enumerate}
\item Choose the list of source lattices or its conjugate with equal
probabilities. Use the same choice for both sources at all $r$.
\item Independently at each $r\mid M$ put $e=v_r(h)$. Take $l$
uniform on $\{0,\ldots,e\}$ and $u_r$ an independent uniform unit
modulo $r^{v_r(M)}$. Set
\[
 D_r=\big(r^l u_r,-r^{e-l}(h/r^e)u_r^{-1}\big).
\]
\item Take the probability that the chosen lattices satisfy all
the inclusions
\begin{equation}\label{test}
 \delta^{-1}(Ax+D_r\bar x)\in F_j\Lambda_{j,r}
 \qquad (x\in\Lambda_{i,r},\ r\mid M).
\end{equation}
\end{enumerate}
Testing a basis is enough. The test uses $A$ and $D_r$ only modulo
$M$, since $\delta$ is a unit and $F_i F_j\mid M$. Forming $D_r$
still requires the \emph{full} valuation of $h$ and its unit part.
Negating $u_r$ at every prime shows $W_{ij}(-A,h)=W_{ij}(A,h)$,
even conditionally on the valuation choices.

Let $\chi=(\frac{-7}{\,\cdot\,})$ and put
\begin{align}
 \rho(h)&=\sum_{d\mid h}\chi(d),&
 Q_*(h)&=\sum_{d\mid h}\chi(d)\big(\tfrac12\log h-\log d\big)
 \quad(h\ge1).\label{Q}
\end{align}
The norm is $\N(a+b\omega)=a^2+ab+2b^2$. It represents $h>0$
precisely $2\rho(h)$ times, by ideal factorization. With $C_{ij}=7F_iF_j$
define
\begin{equation}\label{B}
 \begin{split}
 B_{ij}(q)&=\frac12\sum_{h=1}^{C_{ij}q}
   (1+\one_{7\mid h})\,Q_*(h)
       \sum_{\substack{A\in\OO\\ \N A=C_{ij}q-h}} W_{ij}(A,h),\\
 B(q)&=\sum_{i,j}e_i e_j B_{ij}(q).
 \end{split}
\end{equation}
The origin in the inner sum counts once. The scalar $Q_*$ is classical
up to normalization. At discriminant $-7$ the positive coefficient in
Kudla, Rapoport and Yang \cite[Theorem~1]{KRY} is
$4Q_*(h)+2\rho(h)\log7$, by \eqref{odd} below.

\subsection{The exact correction for generic coincidences}

For a point $z\ne x_i$ of the same order as $x_i$ put
\begin{equation}\label{fixed}
 d_i(z)=\sum_{\ell\mid F_i}\log\ell\
        \EE_\iota v_\ell\big(\iota(\jj(z)-\jj(x_i))\big).
\end{equation}
Here and below $v_\ell(\ell)=1$ and $\iota$ ranges uniformly over
embeddings of any common number field of definition in
$\overline{\Q}_\ell$. Enlarging it changes no average.
Let $\Hcal_q^0 x_i$ be the submultiset of outputs with order
$\OO_{F_i}$. When $q$ is good these are given by ideals of norm
$q$ prime to $F_i$ in this order. Indeed an overlattice with the same
multiplier order is stable under that order and is locally a fractional
ideal. Thus $\#\Hcal_q^0 x_i\le\tau(q)$ and the values in
\eqref{fixed} belong to a fixed finite list.

\begin{main}[Intersection formula]\label{arith}
For every good $q$,
\begin{align}
 I_{ij}(q)&= B_{ij}(q) \qquad(i\ne j),\label{cross}\\
 I_{ii}(q)&= B_{ii}(q)
  +c_{ii}(q)\big(\tfrac12\log q-B_{ii}(1)\big)
  +\sum_{\substack{z\in\Hcal_q^0 x_i\\z\ne x_i}}d_i(z).
 \label{diag}
\end{align}
In particular $|I_{ij}(q)-B_{ij}(q)|\ll\tau(q)\log(2q)$.
The formula is independent of the cusp form and of the separation
of its values.
\end{main}

A cross term cannot return to the target in characteristic zero
since a good degree preserves the order at the primes dividing
$F_+F_-$. On the diagonal, omitting the return from a product of
differences has a cost. For example, take just the maximal order at
conductor $F_i=1$ at $q=1$. Then $I_{ii}(1)=0$ and the nonzero
summands in \eqref{B}, at $h=3,5,6,7$, give
\[
 B_{ii}(1)=5\log3+2\log5+\tfrac12\log7 .
\]
Removing the origin of the binary lattice would change the ramified
term. For the next two examples take the other conductor so that
$11\nmid D$. At $q=11$ the same maximal-order point has two
horizontal returns. Their correction in \eqref{diag} is
$\log11-2B_{ii}(1)$.

For comparison take $F_i=4$ and $q=11$. The last sum in \eqref{diag}
is $2\log2$, although there is no return. Indeed the two ideals above
$11$ are nonprincipal since $(a+2b)^2+28b^2$ cannot be $11$.
Both lead to the other class of this order. To see the contact
explicitly, let $\Phi_2$ be the monic modular polynomial of degree
three in each variable. The two steps down from the maximal order
give
\[
 \frac{\Phi_2(-3375,Z)}{(Z+3375)^2}=Z-16581375,\qquad
 \frac{\Phi_2(16581375,Z)}{Z+3375}=Z^2-cZ+d,
\]
where $c=274917323970000$ and $d=1337635747140890625$.
The omitted factors are the two horizontal kernels and the dual of
the first descending kernel, respectively. The two roots of the
quadratic are the invariants of conductor four. Since
$v_2(c^2-4d)=2$, each difference contributes $\log2$.

\section{The spectral measure of the intersection}\label{green}
We first prove recovery for the geometric table and any approximation
of the quality stated in Theorem~\ref{arith}. This will keep the
arithmetic computation separate from the use of the amplifier.

\subsection{Disks around the CM images}
If $z,z'$ are lifts of CM points of conductors $m,m'$ in $K$, write
$z=(-b+i\sqrt7m)/(2a)$ using a primitive form $[a,b,c]$ with discriminant
$-7m^2$, and similarly for $z'$. Direct substitution gives
\begin{equation}\label{distance}
 \cosh d(z,z')=\frac{2ac'+2a'c-bb'}{7mm'} .
\end{equation}
Whenever $z\ne z'$ the numerator exceeds $7mm'$ by at least one.
Consequently distinct lifts of points of conductors $\ll V$ are
separated by $\gg V^{-1}$. This includes lifts of a single point.
None of these CM points is elliptic. An index-$q$ enlargement of a
lattice with multiplier order $\OO_F$ is stable under $q\OO_F$,
so every quotient has conductor dividing $Fq$. The same statements
hold at every embedding.

For $Y$ large put $\epsilon_0=Y^{-12}$. In a unit disk coordinate
taking a center to zero, use a smooth nonnegative radial probability
density for Euclidean area supported in $|w|<1/2$, scaled by $\epsilon_0$.
Push it to $\mathcal X$ and take its density relative to $\mu$.
Denote it by $p_z$ at center $z$. The construction is independent of
rotations. By \eqref{distance} these disks are embedded and disjoint
for distinct centers among all images of degrees through $Y$. For
each complex embedding $\sigma$ of $L$ put
\[
 \psi^\sigma=p_{x_+^\sigma}-p_{x_-^\sigma}.
\]
The operator $H_q$ is self-adjoint and its local branches are
hyperbolic isometries. Hence $H_qp_z=q^{-1/2}\sum_{y\in\Hcal_q z}p_y$
at the source centers, including all multiplicities. To see this
one can integrate a test function over the source disk, label the
subgroups there by the constant torsion local system, and move each
branch to the image disk. Dual isogenies give self-adjointness.

\subsection{The logarithmic kernel}
For smooth compactly supported densities $v,w$ of mass zero let
$\Delta$ be the nonnegative Laplacian and write
\begin{align}
 \Ecal(v,w)&=-\iint\log|\jj(z)-\jj(z')|\,v(z)\overline{w(z')}
                        \dd\mu(z)\dd\mu(z')\notag\\
            &=2\pi\langle\Delta^{-1/2}v,\Delta^{-1/2}w\rangle .
 \label{energy}
\end{align}
Indeed $\jj$ identifies the compactified coarse curve with the sphere.
In its affine coordinate the potential of $-\log|z-z'|$ solves
the positive Poisson equation with source $2\pi v$ after conformal
change. The logarithmic term at infinity vanishes by zero mass.
The potential extends there and subtracting its mean gives the
inverse Laplacian on the complement of constants. This also proves
\eqref{energy} by integration by parts for our disks away from the
elliptic points. Compare the archimedean pairing in
\cite[(3.3)]{Menares}.

On disjoint disks the average is exactly the negative logarithm at
their centers by the harmonic mean-value property in each disk.
For the same disk at $z$, the cost is
\begin{equation}\label{self}
 \log(1/\epsilon_0)+c_p-\log|2\im(z)\jj'(z)|.
\end{equation}
Indeed the divided difference of the univalent chart is holomorphic
and nonvanishing also on the diagonal. Average its logarithmic
modulus and scale the remaining disk integral. Only the fixed target
centers occur in \eqref{self} for the mixed pairing below.

Use the usual spectral resolution on $\mathcal X$ with an orthonormal
Hecke basis containing $f$ and continuous series
$E(z,1/2+it)$ with measure $dt/(4\pi)$ \cite{Iwaniec}.
Write $d\pi(\xi)$ for counting measure together with this continuous
measure, $\phi_\xi$ for the corresponding eigenfunctions and
$\Lambda_\xi=1/4+t_\xi^2$. Exclude the constant. Define
\begin{equation}\label{measure}
 d\nu(\xi)=\frac{2\pi}{\Lambda_\xi}
   \EE_\sigma|\langle\psi^\sigma,\phi_\xi\rangle|^2\,d\pi(\xi).
\end{equation}
The placement of the embedding average outside the square is essential.

\begin{lemma}\label{read}
For $q\le Y$ and either table in \eqref{table},
\begin{equation}\label{reading}
 b(q)=-\int\lambda_\xi(q)\,d\nu(\xi)+
          O\big(q^{-1/2}\tau(q)\log(2Y)\big).
\end{equation}
For the second table this uses only the bound in
Theorem~\ref{arith}. Moreover,
\begin{align}
 \nu(\{f\})&=\frac{2\pi}{\Lambda_f}
      \EE_\sigma|f(x_+^\sigma)-f(x_-^\sigma)|^2+O_f(\epsilon_0)
      \asymp_f1,\label{atom}\\
 \int d\nu&\ll\log(2Y),&
 \int_{2+|t_\xi|>Y^{40}}d\nu&\ll Y^{-56} .\label{mass}
\end{align}
\end{lemma}

\begin{proof}
Expand $\EE_\sigma\Ecal(H_q\psi^\sigma,\psi^\sigma)$.
By \eqref{leading}--\eqref{I} the terms from distinct centers give
$-I(q)/\sqrt q$. The other terms have total absolute value
$O(q^{-1/2}\tau(q)\log(2Y))$ by \eqref{generic} and \eqref{self}.
The spectral expression for this same pairing is
$\int\lambda_\xi(q)\,d\nu$. This proves \eqref{reading}.
Smoothness on finitely many fixed disks gives \eqref{atom}, whose main
term is positive already from the chosen embedding. For \eqref{mass}
apply \eqref{self} to the two source disks, then use
$\|\psi^\sigma\|_2^2\ll\epsilon_0^{-2}$ and the inverse eigenvalue in
\eqref{measure} for the tail.
\end{proof}

\section{Two bounds for the short average}\label{weights}
Write $T_\xi=2+|t_\xi|$. In the recovery proof $A\ls B$ means
$A\ll_\eps R^\eps B$ for each $\eps>0$, with the fixed data in
Theorem~\ref{stable}. We use this convention only for quantities of
polynomial size in $R$ or for estimates uniform in the stated ranges.

\subsection{Individual multipliers}
For $V=R,S$ write $a_V(\xi)=\sum_n\beta_V(n)\lambda_\xi(n)$
and denote by $a_V^0$ the value with exact input $g=\lambda_f$.
We record the analytic ingredients, including their uniformity.
Uniformly for every $\xi$ in \eqref{measure} and all real $W\ge1$,
\begin{equation}\label{RS}
 |\lambda_\xi(n)|\le\tau(n)n^\theta,\qquad
 \sum_{n\le W}|\lambda_\xi(n)|^2\ll_\eps W^{1+\eps}T_\xi^\eps .
\end{equation}
For cusp forms the first follows at all prime powers from the Satake
bound of Kim and Sarnak \cite[Appendix~2, Proposition~2]{KS}.
For the second see Iwaniec \cite[Lemma~1]{Growth} and its statement
in \cite[p.~9, before (16)]{Suvitie}. For the continuous series use
$\lambda_t(n)=\sum_{ab=n}(a/b)^{it}$. The fixed form satisfies the
usual $\sum_{n\le W}\lambda_f(n)^2\ll_f W$.
All cuspidal parameters here are real and nonzero. Indeed the strip
$|x|\le1/2$, $y\ge\sqrt3/2$ contains the standard domain and its
part inside the unit circle inverts into that domain. The Dirichlet
integral on the strip is therefore at most twice that on the surface.
Horizontal Poincar\'e for zero mean bounds the former below by
$3\pi^2$ times the squared hyperbolic norm on the surface.

\begin{lemma}\label{weyl}
For $T_\xi\le Y^{40}$,
\begin{align}
 \sum_n|\beta_V(n)|^2&\ll V^{-1},&
 \sum_n|\beta_V(n)|&\ll 1,&
 |a_V(\xi)-a_V^0(\xi)|&\ls\eta ,\label{pert}\\
 |a_V^0(\xi)|&\ls\min(1,T_\xi^{2/3}/\sqrt V)
 &&(\xi\ne f).\label{JMbound}
\end{align}
At $f$, $a_V(f)=\kappa_f+O_{f,\eps}(\eta+V^{-1/2+\eps})$
for a constant $\kappa_f>0$ common to both lengths.
\end{lemma}

\begin{proof}
Cauchy--Schwarz with \eqref{RS} and the input hypothesis gives
\eqref{pert}, the constant bound in \eqref{JMbound}, and $O_f(\eta)$
for the perturbation at $f$. To see the remaining bound set
\[
 \mathscr L_\xi(s)=
 \begin{cases}
 L(s,f\times\phi_\xi)&\text{on cusp forms},\\
 L(s+it,f)L(s-it,f)&\text{on the continuous series}.
 \end{cases}
\]
The unmasked series for $\lambda_f(n)\lambda_\xi(n)$ is
$\mathscr L_\xi(s)/\zeta(2s)$ by the local Hecke relations. Mellin
inversion for $a_V^0$ thus has integrand
\begin{equation}\label{mellin}
 \wh u(s)V^{s-1}\frac{\mathscr L_\xi(s)}{\zeta(2s)}
 \prod_{p\mid D}\frac{\mathscr L_{\xi,p}(s)^{-1}}{1-p^{-2s}},
 \qquad \wh u(s)=\int_0^\infty u(v)v^{s-1}\dd v .
\end{equation}
The finite product is uniformly bounded on $\re s\ge1/2$ by the
local parameter bound. At $s=1$ on the diagonal its value is
strictly positive by the convergent local square series.

The Rankin--Selberg pole criterion gives a simple pole at one precisely
when the cuspidal representation is contragredient to that of $f$.
Here $f$ is self-dual and its normalized newvector is unique up to
sign. No further pole can arise from a twist by $|\cdot|^{it}$,
since preserving the central character forces $2t=0$.
The diagonal residue in the unmasked series is positive.

One can also see the parity issue by unfolding. For equal parities pair
$f\overline{\phi_\xi}$ against the ordinary Eisenstein series.
At one the residue is proportional to the inner product, and
the Mellin integral of the two $K$-Bessel functions is nonzero there
by its gamma product. For opposite parities raise $f$ by
$iy\partial_x+y\partial_y$ and unfold against the weight-two
Eisenstein series obtained by raising and dividing by $s$.
The constant residue is killed. The $y$-derivative cancels between
the two Fourier signs, and the $x$-derivative gives the same Bessel
integral at $s+1$, again nonzero at $s=1$. The continuous numerator
is entire since the fixed standard $L$-function is entire.

For clarity the subconvex input we use for a varying cusp form is
\begin{equation}\label{sub}
 |\mathscr L_\xi(1/2+iv)|\ll_{f,\eps}
       T_\xi^{2/3+\eps}\qquad (|v|\le |t_\xi|^{2/3},\ |t_\xi|\gg_f1).
\end{equation}
Use Jutila and Motohashi \cite[pp.~243--246, (1.5)--(1.8)]{JM4}.
Their fixed form may be real analytic. Their varying basis consists
of real-analytic Hecke forms on the full modular group, with
$\kappa_j=|t_\xi|$, and their series is
$\zeta(2s)\sum\lambda_f(n)\lambda_\xi(n)n^{-s}$. Both parities occur.
In their Lemma~1, (2.3), the shift is
$(1-\epsilon_f\epsilon_\xi)/2$ for reflection signs
$\epsilon_f,\epsilon_\xi$. Continuity includes zero and conjugation
gives negative $v$. Outside this range polynomial growth in
$T_\xi+|v|$ suffices,
by the degree-four functional equation
\cite[(4.36), Proposition~4.41]{MS} and convexity. For continuous
$\xi=t$ apply \cite[(1.1)]{JM2} to both factors, giving
$\ll_{f,\eps}(T_\xi+|v|)^{2/3+\eps}$ on the critical line.

Shift \eqref{mellin} from $\re s=2$ to $1/2$. The reciprocal of
$\zeta(1+2iv)$ costs $O(\log(2+|v|))$ and vanishes at $v=0$.
One may approach this line from the right by the classical zero-free
region at one. Rapid decay of $\wh u$ absorbs the polynomial bounds
for $|v|>|t_\xi|^{2/3}$, with an arbitrarily large power saving in
large $T_\xi$. Bounded cusp parameters give a fixed finite set.
This proves \eqref{JMbound}. The diagonal residue in \eqref{mellin}
is $\kappa_f>0$ since $\wh u(1)>0$, with the stated shifted-line
error.
\end{proof}

\subsection{Counting repeated CM images}

\begin{lemma}\label{merge}
Let $V$ be large and let $b_n$ be complex coefficients on good
indices $V/2<n\le V$. At a fixed embedding, merge equal centers of
$\sum_n b_n H_n\psi^\sigma$, writing it as $\sum_z h_z p_z$.
Then
\begin{equation}\label{mergebd}
 \sum_z|h_z|^2\ll_\eps V^\eps\sum_n |b_n|^2 .
\end{equation}
\end{lemma}

\begin{proof}
It suffices to treat one source of conductor $F$. A target lattice
$J$ has order of conductor $Fd$ with $d\mid n$. Indeed the primes
of $F$ are unchanged and the conductor divides $Fn$. Let $J^\circ$
be its largest $\OO_F$-stable sublattice. It has index $d$ and
multiplier order $\OO_F$. At a prime $r\mid d$, up to a common
local scaling $J_r=\Z_r+r^a\OO_r$ as in Lemma~\ref{sources}, with
$a=v_r(d)$. The largest $\OO_r$-ideal in this lattice is $r^a\OO_r$:
multiply $x+y\omega$ also by $\omega$ and compare coefficients.
Elsewhere $J^\circ_r=J_r$.

A map from the source to $\C/J$ has image lattice stable under
$\OO_F$. It factors through $\C/J^\circ$ with first degree $n/d$.
There are $O_F(\tau(n/d))$ such first maps by the argument of
\eqref{generic}, since $\C/J^\circ$ is one of finitely many classes.
There are $O_F(\sum_{m\mid d}m)$ possible targets at conductor $Fd$:
each is a degree-$d$ quotient of one of those classes. Counting maps
bounds the subgroup multiplicity. It follows that
\[
 \sum_z |h_z|^2\ll_\eps V^\eps
       \sum_{d\le V}d\left(\sum_{\substack{n\sim V\\d\mid n}}
                                   \frac{|b_n|}{\sqrt n}\right)^2
   \ll_\eps V^{2\eps}\sum_n |b_n|^2.
\]
Here $n\sim V$ denotes the stated interval. For the last inequality
use $\sum_{n\sim V,\ d\mid n}1/n\ll1/d$ and sum $\tau(n)|b_n|^2$.
Rescale $\eps$.
\end{proof}

\subsection{A bound for a whole spectral tail}

\begin{lemma}\label{pack}
For $1\le U\le S$ the actual, possibly perturbed short average satisfies
\begin{equation}\label{packed}
 \int_{\Lambda_\xi\ge U^2}|a_S(\xi)|^2\,d\nu(\xi)
       \ls S^{-1}(1+S/U)^2.
\end{equation}
\end{lemma}

\begin{proof}
We give the local estimate since it accounts for the logarithmic
cost of very small disks. For a smooth function $v$ lifted to the
hyperbolic disk $\mathcal D_z$ of radius $1/U$ about a lift of $z$,
\begin{equation}\label{disk}
 |\langle p_z,v\rangle|^2
 \ll \log(2/\epsilon_0)\int_{\mathcal D_z}|\nabla v|^2\dd\mu
        +U^2\int_{\mathcal D_z}|v|^2\dd\mu .
\end{equation}
In Euclidean disk coordinates the outer radius $b=\tanh(1/(2U))$
is comparable to $1/U$. Write $m(r)$ for the circular mean of $v$.
For $0<r\le\epsilon_0/2$ and $b/2\le t\le b$, radial integration
and Cauchy--Schwarz give
\[
 |m(r)-m(t)|^2\ll \log(b/r)\int_{\mathcal D_z}|\nabla v|^2\dd\mu
\]
by conformal invariance of the Dirichlet integral. Average in $t$
with normalized annular area and in $r$ with the probability from
$p_z$. Its logarithmic moment is $O(\log(2/\epsilon_0))$. Bounding
the outer mean by its second moment proves \eqref{disk}.

For each embedding, write $\Acal_S\psi^\sigma=\sum_z h_z p_z$.
By \eqref{pert} and Lemma~\ref{merge}, $\sum_z|h_z|^2\ls S^{-1}$.
By \eqref{distance} every lifted point belongs to $O((1+S/U)^2)$
of the disks in \eqref{disk}, counting all translates. Indeed balls
of a sufficiently small radius $c/S$ about their centers are
disjoint and lie in a ball of radius $1/U+c/S$. This counts repeated
lifts at the cusp even when the larger disks fail to embed.
Cauchy--Schwarz now gives
\[
 |\langle\Acal_S\psi^\sigma,v\rangle|^2
 \ls S^{-1}(1+S/U)^2
       \big(\|\nabla v\|_2^2+U^2\|v\|_2^2\big).
\]
The bound extends by density to the form domain. On the spectral
subspace $\Delta\ge U^2$ the second term is at most the first.
Dualize there in the Dirichlet norm, multiply by $2\pi$ and average
over $\sigma$. This yields \eqref{packed} for the full resolution.
\end{proof}

\subsection{Combining the two estimates}
\begin{prop}\label{off}
For all three choices of $(k,\gamma)$,
\begin{equation}\label{outside}
 \int_{\xi\ne f}|a_R(\xi)|^k|a_S(\xi)|^2\,d\nu(\xi)
          \ls S^{-1}+\eta^k .
\end{equation}
\end{prop}

\begin{proof}
The tail $T_\xi>Y^{40}$ is negligible even with an additional
factor $\lambda_\xi(n)$ for $n\le X$: by \eqref{pert} and
$|\lambda_\xi(m)|\le\tau(m)\sqrt m$ the integrand in absolute value
is $\ls\sqrt{XN}$, and \eqref{mass} applies. On the remaining range
we have $|a_R|,|a_S|\ls1$. For $T_\xi\ge S$ take $U=S/4$ in
\eqref{packed}, giving $\ls S^{-1}$ for large $R$. Below $S$ use
\[
 |a_R|^k\ll_k |a_R^0|^k+|a_R-a_R^0|^k .
\]
The second term integrated against $|a_S|^2d\nu$ costs $\ls\eta^k$
by \eqref{mass} and \eqref{pert}. It is important that $a_S$ here
and in \eqref{packed} uses the perturbed input.

Consider a dyadic shell $T\le T_\xi<2T$ below $S$, omitting $f$.
By \eqref{JMbound} its remaining contribution is at most
\begin{equation}\label{shell}
 \ls R^{-k/2}T^{2k/3}
  \min\left\{\frac{S}{T^2},\ \frac{T^{4/3}}S+\eta^2\right\}.
\end{equation}
The first estimate uses \eqref{packed} with $U=T/4$ for $T\ge4$
and \eqref{mass} for the bounded range. The second applies
\eqref{JMbound} also at length $S$, then \eqref{mass}.

For $k=3$ use the first bound throughout. The powers of $T$ cancel
and $R^{-3/2}S\asymp S^{-1}$. For $k=4$ the additional factor
$T^{2/3}/\sqrt R$ is bounded. For $k=2$ split at $T=S^{3/5}$.
Below the split the second bound gives
\[
 R^{-1}T^{8/3}/S + R^{-1}T^{4/3}\eta^2
 \ll R^{-1}S^{3/5}+\eta^2 .
\]
Above the split the first bound gives $R^{-1}S T^{-2/3}\le
R^{-1}S^{3/5}$. Our choice $S=\lfloor R^{5/8}\rfloor$ makes this
$\asymp S^{-1}$. Summing the shells proves \eqref{outside}.
\end{proof}

\section{The normalization and all common divisors}\label{ratio}

We now show why the error allowed in \eqref{reading} survives
the expansion \eqref{expand}. A bound just for coprime inputs would
not suffice for iteration. Put
\[
 E_*=(R^{-1/2+\theta}+\eta)^k (S^{-1/2+\theta}+\eta)^2 .
\]

\begin{lemma}\label{coeff}
For $m\le N$,
\begin{equation}\label{alpha}
 |\alpha_m|\ls m^{-1/2} E_*,\qquad E_*\ll S^{-1}+\eta^k .
\end{equation}
\end{lemma}

\begin{proof}
On its support $|\beta_V(n)|\ls V^{-1/2}(V^{-1/2+\theta}+\eta)$,
since each individual error is at most $\eta\sqrt V$. Fix an order
of multiplication. In a term contributing to $H_m$ let $c$ be the
product of the divisors used in the successive Hecke relations.
The product of the $k+2$ input indices is $mc^2\le N$. For fixed
$c,m$ the ordered factorizations of $mc^2$ into inputs and of $c$
into the $k+1$ divisors number $O_\eps(N^\eps)$, by the divisor
bound in fixed length. These two lists determine all intermediate
indices. Each term is $\ls N^{-1/2}E_*$. Summing over
$c\le\sqrt{N/m}$ proves the first assertion. For the second use
$k(1/2-\theta)\ge\gamma$ and $\eta\le1$.
\end{proof}

Insert \eqref{reading} into \eqref{output}. The total cost of its
errors at a fixed $n$ is
\begin{equation}\label{contraction}
 \ls \frac{E_*}{\sqrt n}\sum_{d\mid n}
              \sum_{\substack{m\le N\\d\mid m}}\frac{d}{m}
 \ls \frac{E_*}{\sqrt n}.
\end{equation}
Each inner sum is at most $1+\log N$. In particular the estimate
includes every return to the index one. For the main term the full
Hecke identity gives
\begin{equation}\label{spectral}
 P_g(n)=-\int\lambda_\xi(n)a_R(\xi)^k a_S(\xi)^2\,d\nu(\xi)
      +O_\eps(R^\eps n^{-1/2}E_*).
\end{equation}

\begin{proof}[Proof of Theorem~\ref{stable}]
Let $C_g=\nu(\{f\})a_R(f)^k a_S(f)^2$. By \eqref{atom} and
Lemma~\ref{weyl}, $C_g$ is bounded above and below by positive
constants for large $R$. By \eqref{RS} each vector
$(\lambda_\xi(n))_{n\le X}$ with $T_\xi\le Y^{40}$ has
$\|\cdot\|_{[X]}$ and $\max_{n\le X}n^{-\theta}|\cdot|$ both
$\ls1$. Apply the triangle inequality in these two norms to
\eqref{spectral}, using Proposition~\ref{off} and the tail estimate
in its proof. By Lemma~\ref{coeff} we obtain
\[
 \|P_g+C_g\lambda_f\|_{[X]}
    +\max_{n\le X}n^{-\theta}|P_g(n)+C_g\lambda_f(n)|
      \ls S^{-1}+\eta^k .
\]
In particular $-P_g(1)=C_g+o(1)$ uniformly. Subtract
$\lambda_f(n)P_g(1)$ from $P_g(n)$ and apply \eqref{RS} to $f$
before dividing. This proves \eqref{error}. Replacing the two
multipliers at $f$ by their limiting values before taking this ratio
would in general incur an error of first order in $\eta$.
\end{proof}

\begin{cor}[The positive cases]\label{positive}
For $k=2,4$, $U^2\le X$ and any complex vector $z$ indexed by
$m\le U$, let
$K_g(m,n)=-\sum_{d\mid(m,n)}P_g(mn/d^2)$. Then
\begin{align*}
 z^*K_g z &= C_g\left|\sum_{m\le U}z_m\lambda_f(m)\right|^2
        +Q_g(z)+O_\eps(R^\eps E_*\|z\|_2^2),\\
 0\le Q_g(z)&\ls U(S^{-1}+\eta^k)\|z\|_2^2 .
\end{align*}
\end{cor}
\begin{proof}
The off-$f$ integral of $|\sum z_m\lambda_\xi(m)|^2$ with weight
$a_R^k a_S^2$ is nonnegative. Cauchy--Schwarz, \eqref{RS} and
\eqref{outside} give its bound, with the far tail handled by
\eqref{mass} and the trivial pointwise bound as above. The arithmetic
errors in \eqref{spectral} cost $\ll_\eps R^\eps E_*$ times
\[
 \sum_{d\le U}\left(\sum_{a\le U/d}\frac{|z_{da}|}{\sqrt a}\right)^2
 \le (1+\log U)\sum_{m\le U}\tau(m)|z_m|^2 .
\]
Absorb the divisor and logarithm. Positivity is asserted for the
spectral part only.
\end{proof}

\section{Counting homomorphisms at the nonsplit primes}\label{counts}

We turn to the proof of Theorem~\ref{arith}. Let $q$ be good. By
the product formula,
\begin{equation}\label{finite}
 I_{ij}(q)=\sum_\ell(\log\ell)\,\EE_\iota L_\ell(q),\qquad
 L_\ell(q)=\sum_{\substack{y\in\Hcal_q x_i\\y\ne x_j}}
        v_\ell\big(\iota(\jj(y)-\jj(x_j))\big).
\end{equation}
In a local calculation we fix $i,j,\iota$, extending the field
as necessary. We first compute a sum of homomorphism counts, then
compare it with \eqref{finite}. This order of proof matters when
$\ell\mid q$, since the kernel need not lift uniquely.

\subsection{Lifts and integral denominators}

For nonsplit $\ell$, write $W=W(\overline{\F}_\ell)$ for the ring of
Witt vectors. We measure lifting depth in powers of $\varpi$, so at
seven a depth of two corresponds to one power of seven. Our rings,
uniformizers and ramification indices are
\[
 (\mathcal R,\varpi,e_\ell)=
 \begin{cases}
  (W,\ell,1)&\chi(\ell)=-1,\\
  (W[\delta],\delta,2)&\ell=7 .
 \end{cases}
\]
We use good models over $\mathcal R$. At an inert prime use the
rational model
\[
 E_0:\quad y^2+xy=x^3-x^2-2x-1
\]
of discriminant $-343$ and invariant $-3375$. At $7$ use the
Legendre function
\begin{equation}\label{leg}
 J(T)=256\,\frac{(1-T+T^2)^3}{T^2(1-T)^2}.
\end{equation}
Here $v_7(-3375-1728)=1$ and $J(T)-1728$ is $(T+1)^2$ times
a unit at $-1$. Substitute $T=-1+\delta z$ in $J(T)+3375$ and
divide by $\delta^2$. Modulo $\delta$ the resulting equation has
a nonzero simple root in the algebraically closed residue field.
Hensel lifting gives a good Legendre model. Fix an identification
over the algebraic closure with the original curve. All CM operations
on $E_0$ descend over the fraction field, since in characteristic
zero the tangent action determines the endomorphism and its scalars
are in $K$. They extend over the good model. Both $\phi_i$ and all
prime-to-$\ell$ quotients under consideration exist over $\mathcal R$
by finite \'etaleness and strict henselianity.

Let $r_a(n)$ be the number of homomorphisms of degree $n$ from
$x_i$ to $x_j$ over $\mathcal R/\varpi^a$ and put
$r_\infty(n)=2c_{ij}(n)$. Homomorphisms over a thickening inject
under reduction by rigidity. We use the classical CM reduction theorem and the description of
endomorphisms of supersingular elliptic curves
\cite[Ch.~III, \S7]{GZ}. The supersingular endomorphism ring
$\mathcal D$ of the special fiber of $E_0$ is a maximal quaternion
order of reduced discriminant $\ell$. We use the canonical lifting
formula of Gross \cite[Proposition~3.3]{Gross}, in the form
\cite[(6.6) and the following line]{LV}:
\begin{equation}\label{gross}
 \End_{\mathcal R/\varpi^a}(E_0)=
       \OO+\varpi^{a-1}\mathcal D\ \subset\ \mathcal D.
\end{equation}
Here the CM order is maximal, and the base is the completed
unramified extension of the local CM field. At $7$ the prime
ideal in the formula is generated by $\delta$, not by $7$.
Equivalently one uses the local order for the formal group
\cite[Theorem~1.4]{Wewers} and Serre--Tate lifting of a homomorphism.
All prime-to-$\ell$ conditions below concern the fixed quotient maps.

\begin{lemma}\label{transfer}
The operation $\psi\mapsto v=\phi_j^\vee\psi\phi_i$ identifies the
maps counted by $r_a(n)$ with elements of \eqref{gross} of degree
$F_iF_j n$ satisfying
\begin{equation}\label{contain}
 v\Lambda_{i,r}^\iota\subset F_j\Lambda_{j,r}^\iota
       \quad(r\mid M).
\end{equation}
Here the superscript denotes transport of both kernels by the
embedding, in a fixed identification of the prime-to-$\ell$ Tate
modules of $E_0$. The elements lying in $K$ account for exactly
$r_\infty(n)$ maps.
\end{lemma}

\begin{proof}
On rational Tate modules the pulled-back lattice
$\phi_i^{-1} T_r(x_i)$ is precisely the lattice in \eqref{lat}
transported to this embedding. The inverse rational map is
$\phi_j v\phi_i^\vee/(F_iF_j)$. Its integrality on these lattices
is \eqref{contain}, since $(\phi_i)^{-1}=\phi_i^\vee/F_i$.
Equivalently the numerator kills the full $F_iF_j$-torsion.
This can be checked on the special fiber by finite \'etaleness.
The numerator then factors through multiplication by $F_iF_j$,
also on the thickening. The same argument works in characteristic
zero. Since $\mathcal D\cap K=\OO$ and all its elements lift, the
last assertion follows.
\end{proof}

\subsection{Two norm equations}

At inert $\ell$ let $\pi$ be Frobenius on the rational special
fiber. It conjugates $K$ by the bar and has square $-\ell$.
Indeed Frobenius acts by the nontrivial automorphism on the CM
endomorphisms. The resulting anticommutation with $\delta$ forces
trace zero, also at $\ell=3$. Its norm is $\ell$. The elements of
\eqref{gross} with the degree required for $r_a(q)$ are precisely
\begin{equation}\label{inertbasis}
 \begin{aligned}
 v&=\delta^{-1}(A+\ell^{a-1}C\pi),&
 \N A+\ell^{2a-1}\N C&=7F_iF_j q,\\
 A&\equiv \kappa_\ell\ell^{a-1}C\pmod{\delta},&
 \kappa_\ell^2&\equiv-\ell\pmod7 ,
 \end{aligned}
\end{equation}
where $A,C\in\OO$ and one sign of $\kappa_\ell$ is fixed by the
order. To verify this at depth one, the trace discriminant of
$\OO+\OO\pi$ is $(7\ell)^2$ in absolute value, by the two orthogonal
summands. Its index in $\mathcal D$ is seven. At seven, pairing
with the two summands by the trace puts both coefficients in the
inverse different $\delta^{-1}\OO$ locally, since $\ell$ is a unit.
There is no other denominator by the index. The index-seven
overorder thus gives a line in $(\OO/\delta)^2$, on which norm
integrality requires $A^2+\ell C^2=0$ over $\F_7$. This proves
the congruence. Applying \eqref{gross} gives \eqref{inertbasis}
at every depth.

At $7$ choose an automorphism $J_0$ of the special curve with
$J_0^2=-1$. It exists since the invariant is $1728$ in the residue
field. The reduction of $\delta$ has purely inseparable degree seven.
On a $1728$ model over $\F_7$ it is Frobenius followed by an
automorphism. Frobenius inverts $J_0$ and the automorphism group is
cyclic of order four. Thus $J_0\delta=-\delta J_0$.
The order $\OO+\OO J_0$ has trace discriminant of absolute value
$7^2$, so it is maximal. Now \eqref{gross} gives
$\OO+\delta^{a-1}\OO J_0$, or
\begin{equation}\label{rambasis}
 v=\delta^{-1}(A+\delta^a C J_0),\qquad
 \N A+7^a\N C=7F_iF_j q,\qquad A,C\in\OO.
\end{equation}
The norm equation already forces $\delta\mid A$.

\subsection{Why the two kernels share one random multiplier}

In either basis the maps to be counted after subtracting
$r_\infty(q)$ are exactly those with $C\ne0$. Write
$h=\ell^{2a-1}\N C$ in \eqref{inertbasis} and $h=7^a\N C$
in \eqref{rambasis}. We claim the averaged test for the antilinear
part is exactly \eqref{test}.

Fix a reference embedding and enlarge to a normal field containing
the $M$-torsion of the rational $E_0$. In split coordinates on the
Tate module $\pi$ acts as $x\mapsto u_0\bar x$ with
$u_0\bar u_0=-\ell$, and $J_0$ in \eqref{rambasis} has the same
description with product $-1$. Thus the coefficient multiplying
$\bar x$ inside the parentheses always has product $-h$. Its
two valuations are those of $C$. These assertions are unchanged
by using the chosen good model at seven.

An automorphism fixing $K$ multiplies both source lattices by
one unit $c$ modulo $M$. Moving that multiplier from \eqref{contain}
to $v$ leaves $A$ unchanged and multiplies the antilinear coefficient
by $\bar c/c$. The reduced CM representation over $K$ is onto
$(\OO/M\OO)^\times/\operatorname{im}\OO^\times$ by the ray class
theorem \cite[Theorem~1.4]{BC}, since $K$ has class number one.
The ratio kills the signs and maps onto
$\prod_{r\mid M}\{(u,u^{-1})\bmod r^{v_r(M)}\}$ by the Chinese
remainder theorem. It is therefore uniform on that product. The
other Galois coset conjugates the entire list of lattices first,
up to a common unit absorbed in the same distribution. This is a
single choice of conjugation even when $M$ has several prime factors.

For $C$ counted at a represented positive norm, unique ideal
factorization and the two generators per ideal give independent
uniform valuation splits $(l,v_r(h)-l)$ at $r\mid M$. The remaining
unit randomness now gives precisely $D_r$ in \eqref{test}. If the
norm is unrepresented its count is zero. In the inert case there
is one extra condition on $A$. For fixed $C$ with $7\nmid h$,
exactly one of $A,-A$ satisfies the congruence in \eqref{inertbasis}
by the norm equation. Their averaged inclusion probabilities agree
even before averaging the valuation splits. If $7\mid h$, both
coordinates vanish modulo $\delta$ and the congruence is automatic,
including when $A=0$.

\begin{prop}\label{exactdepth}
For every good $q$ one has the finite identity
\begin{equation}\label{depth}
 B_{ij}(q)=
 \sum_{\ell\ {\rm nonsplit}}\frac{\log\ell}{2e_\ell}
   \sum_{a\ge1}\big(\EE_\iota r_a(q)-r_\infty(q)\big).
\end{equation}
\end{prop}

\begin{proof}
For an inert $\ell$ the preceding count gives, with the factor
$1/2$ for maps already applied,
\[
 \frac12\big(\EE_\iota r_a(q)-r_\infty(q)\big)
 =\frac12\sum_{\substack{1\le h\le C_{ij}q\\\ell^{2a-1}\mid h}}
 (1+\one_{7\mid h})\rho(h/\ell^{2a-1})
                 \sum_{\N A=C_{ij}q-h} W_{ij}(A,h).
\]
At seven there is no congruence loss, and the number of $C$ for
a given $h$ summed over $a\ge1$ is $2v_7(h)\rho(h)$. The factor
$1/(2e_7)$ in \eqref{depth} is $1/4$. Finally,
\begin{equation}\label{odd}
 Q_*(h)=
 \sum_{\chi(\ell)=-1}(\log\ell)
        \sum_{\substack{a\ge1\\\ell^{2a-1}\mid h}}\rho(h/\ell^{2a-1})
      +\tfrac12(\log7)v_7(h)\rho(h).
\end{equation}
Indeed the Dirichlet series of \eqref{Q} for $Q_*$ is
$\tfrac12\zeta(s)L(s,\chi)(-\zeta'/\zeta+L'/L(s,\chi))$,
where the two logarithmic derivatives are evaluated at $s$.
The split terms cancel, the inert odd powers remain, and
$\rho(h/7^a)=\rho(h)$ for $7^a\mid h$. This proves \eqref{odd}
and gives \eqref{B} exactly. Both norm equations bound the depths
and primes for $C\ne0$.
\end{proof}

\subsection{A common determinant line}\label{determinant}
There is a useful way of keeping the local weights integral throughout
the addition over $h$. We use the negative restriction in Diaconu
\cite[Proposition~10.3.1 and \S10.3.2]{Diaconu} at discriminant $-7$.
The issue here is that the averaging denominators in $W_{ij}$ grow
with $h$. A fixed multiplier suffices for all $q$.

Put $U=\Z[\zeta_7]$, where $\zeta_7$ is a primitive seventh root of
unity, and $J_M=2\vphi(M)$, where $\vphi$ is Euler's totient. For
the two signs define $d_\pm(Z)=\prod_{\chi(v)=\pm1}(Z-\zeta_7^v)$
with $v$ taken modulo seven. For $a\ge1$ put
\begin{equation}\label{diaconu}
 m_{p^a}=
 \begin{cases}
 \displaystyle\left.
 \frac{d_-(Z^{p^a})}{d_{-\chi(p)}(Z^{p^{a-1}})}
                 \right|_{Z=\zeta_7} & p\ne7,\\[4pt]
 d_-(1)&p=7 .
 \end{cases}
\end{equation}
The quotient is taken in the polynomial ring before evaluation.

\begin{cor}\label{line}
For every positive integer $q$ and each pair $i,j$ there is a product
$M_{ij}(q)$ of the multipliers \eqref{diaconu}, with nonnegative
integer exponents, such that
\begin{equation}\label{uniformline}
 12J_M B_{ij}(q)=\log[U:M_{ij}(q)U].
\end{equation}
Thus $12J_M B(q)$ is the logarithm of the ratio of the indices
for the products $M_{++}M_{--}$ and $M_{+-}M_{-+}$, in that order.
They act on the same line $\bigwedge_{\Z}^{6} U$ by their determinants.
\end{cor}

\begin{proof}
For this discriminant Diaconu's formula is
\[
 \log[U:m_{p^a}U]=3(1-\chi(p^a))\log p .
\]
Indeed for $p\ne7$ put $x=\zeta_7^{p^{a-1}}$. Each denominator
root $w$ contributes the polynomial quotient
$(X^p-w^p)/(X-w)$ at $X=x$. It is a unit if $w\ne x$, since
$(1-(w/x)^p)/(1-w/x)$ is a cyclotomic unit. For $w=x$ it is
$p x^{p-1}$, occurring precisely when $\chi(p^a)=-1$. At seven
the three factors of $d_-(1)$ each have norm seven. This verifies
the formula including the ramified prime.

By \eqref{odd} we have
\[
 6Q_*(h)=\sum_{p^a\mid h,\ a\ge1}\rho(h/p^a)\log[U:m_{p^a}U].
\]
Omit factors of index one. All remaining primes $p$ are nonsplit.
For each summand of \eqref{B} and each such $p^a\mid h$, give
$m_{p^a}$ the exponent
\[
 (1+\one_{7\mid h})\,J_M\,\rho(h/p^a)W_{ij}(A,h).
\]
It is an integer. The test has sample size
$J_M\prod_{r\mid M}(1+v_r(h))$, while every $r\mid M$ splits,
is different from $p$, and contributes exactly $1+v_r(h)$ to the
factorization of $\rho(h/p^a)$. This proves the claimed integrality
even when an inert factor makes $\rho$ vanish. Multiplying the
specified factors, adding exponents on repetition, gives
\eqref{uniformline}.
\end{proof}

An inclusion of the two image lattices would give an inequality
between their indices. The following example rules out either
inclusion in general. It concerns the arithmetic data alone.

\begin{prop}\label{twoorders}
Take the principal lattices $\Lambda_i=F_i^{-1}\OO_{F_i}$ with
$(F_+,F_-)=(1,22)$ and $q=3$. Write $R_{\rm ind}$ for the index
of $M_{++}M_{--}U$ in $U$ divided by the index of $M_{+-}M_{-+}U$.
Then
\[
 v_{10163}(R_{\rm ind})=528,\qquad v_{461}(R_{\rm ind})=-1056.
\]
In particular neither image lattice contains the other.
\end{prop}

\begin{proof}
Here $J_M=440$. Both primes in the statement are inert. A coefficient
of $\log p$ can occur only at $h$ divisible by $p$, with
$h+\N A$ equal to $21$, $462$ or $10164$.

We detail the test at $2$ and $11$. Combine the two local conditions
by the Chinese remainder theorem. In split coordinates write
$A=(A_1,A_2)$ and $D_r=(x,y)$, so $xy=-h$. Up to a common unit
the matrix in \eqref{test} is
$\left(\begin{smallmatrix}A_1&x\\-y&-A_2\end{smallmatrix}\right)$.
The larger source lattice is generated locally by $(1,1)/22$ and
$(0,1)$, and its target after multiplication by $22$ consists of
integral pairs with equal coordinates modulo $22$.
Thus for $--$ we need
\[
 A_1+x\equiv A_2+y\equiv A_2+x\equiv0\pmod {22},
 \qquad A_1+A_2+x+y\equiv0\pmod {484}.
\]
These conditions suffice as well. For $A=\pm1$ and $h=10163$
we have $y\equiv x^{-1}\pmod{484}$, and the last congruence follows
from $x\equiv-A\pmod{22}$ by squaring $x+A$. For either cross term
with $A=\pm1$ and $h=461$, testing the two generators gives just
$x\equiv y\equiv-A\pmod{22}$. In each case the probability is
$1/\vphi(22)=1/10$.

For $p=10163$ only $--$ with $h=p$ is possible. For $p=461$
both cross terms have $h=p$. In all three evaluations $\N A=1$,
so the two choices $\pm1$ contribute $\frac1{10}\log p$ to
\eqref{B}. It remains to check $--$ for $461$.
For $A=a+b\omega$ the necessary congruence $A_1\equiv A_2\bmod 22$
forces $b=22j$. Thus
\[
 h=10164-(a+11j)^2-847j^2>0 .
\]
For $|j|=0,1,2,3$ the least absolute square roots of
$10164-847j^2$ modulo $461$ are respectively $57,112,113,202$.
Only $57$ is possible, giving $h=15\cdot461$. The coefficient
vanishes because $\rho(15)=0$ in \eqref{odd}. Multiplication by
$12J_M$ now gives both valuations. An inclusion would force one
index to divide the other.
\end{proof}

This failure of divisibility is compatible with
Corollary~\ref{positive}, which asserts positivity for a filtered
spectral contribution.

\section{From lift counts to intersection lengths}\label{contacts}

We compare \eqref{depth} with \eqref{finite} at the nonsplit
places. There are two corrections. A generic equality has to be
removed even at depths where the target has extra automorphisms.
A prime dividing the degree can also occur through a cyclic
quotient whose field of definition is ramified.

\subsection{An isomorphism count with markings}

At one embedding put
\[
 w_a=\tfrac12|\Aut(x_j\bmod\varpi^a)|,\qquad
 h_{\ell,j}=\frac{1}{e_\ell}\sum_{a\ge1}(w_a-1).
\]
The notation suppresses the embedding in both quantities. For
$\ell\nmid n$ we claim that
\begin{equation}\label{etale}
 L_\ell(n)=
 \frac{1}{2e_\ell}\sum_{a\ge1}\big(r_a(n)-r_\infty(n)\big)
                 -c_{ij}(n)h_{\ell,j}.
\end{equation}

We give the marking argument for the length formula
\cite[Proposition~2.3]{GZ85}, including residue characteristic
three and pairs of the same order. On two good elliptic curves over a strictly henselian
discrete valuation ring of odd residue characteristic, order
the three nonzero two-torsion points of the first and let $t$
be its Legendre parameter. The six orderings on the other give
the six roots, counted with multiplicity, of the numerator of
$J(T)-\jj(x_j)$ in \eqref{leg}. Its leading coefficient and the
Legendre denominators are units. For distinct generic invariants
we therefore have
\begin{equation}\label{leglength}
 v_\ell(\jj(y)-\jj(x_j))=\sum_{t'}v_\ell(t-t')
  =\frac{1}{2e_\ell}\sum_{a\ge1}
       \#\operatorname{Isom}_{\mathcal R/\varpi^a}(y,x_j)
\end{equation}
over our base. Indeed each equality of ordered parameters at
depth $a$ gives exactly two isomorphisms respecting the markings.
The affine map on the quotient lines sending the three ordered
roots to one another is prescribed, and the lift uses either
square root of a unit. This works over the thickenings since two
is invertible. At three all six matches can occur on reduction.
The first equality also applies over any common extension, with
$v_\ell(\ell)=1$ throughout.

When $\ell\nmid n$, every degree-$n$ map at depth $a$ has an
\'etale kernel lifting uniquely to the base, followed by an
isomorphism to the target. Thus $r_a(n)$ counts exactly the
isomorphisms for all outputs. Subtracting the full contribution
$2c_{ij}(n)w_a$ from the equal outputs proves \eqref{etale}.
Finiteness follows also from \eqref{depth}, since for degree one
at $x_j$ the count is $2w_a$. In particular
\begin{equation}\label{wa}
 \sum_{\ell\ {\rm nonsplit}}\log\ell\,\EE_\iota h_{\ell,j}=B_{jj}(1).
\end{equation}

\subsection{A cyclic quotient at an inert prime}

Suppose $\ell$ is inert. Let $E$ be a prime-to-$\ell$ quotient
of a source over $W$. It has supersingular reduction. For $t>0$,
each of the $d_t=\ell^{t-1}(\ell+1)$ cyclic subgroups of order
$\ell^t$ gives a quotient reducing to the $t$-fold Frobenius twist
of the special fiber of $E$. Indeed the special isogeny is purely
inseparable since the source is supersingular. All curves and
isogenies here may be taken over a common finite extension of
$\operatorname{Frac}(W)$ with good reduction, using the finite flat
closure of the subgroup in the torsion.

\begin{lemma}\label{cyclic}
For any such cyclic quotient $E'$ and any Legendre marking of
$E'$ agreeing on reduction with one on the fixed target $x_j$,
the difference of their parameters has valuation $1/d_t$.
\end{lemma}

\begin{proof}
The field of definition of a cyclic subgroup over
$\operatorname{Frac}(W)$ has degree at most $d_t$. The two-torsion
on $E$ is rational and the isogeny has odd degree, so every ordered
parameter of $E'$ lies in that field. Each positive valuation is
therefore at least $1/d_t$.

For the opposite inequality take integral formal coordinates and
write $v$ for $v_\ell$. All points of $\ell$-power order on $E$
reduce to zero. A point of exact order $\ell^s$ has formal parameter
of valuation
\[
 u_s=\frac{1}{\ell^{2(s-1)}(\ell^2-1)} .
\]
Indeed $[\ell](T)$ over the unramified base has linear coefficient
$\ell$, all coefficients below degree $\ell^2$ divisible by $\ell$,
and a unit at degree $\ell^2$. The first Newton polygon gives $u_1$.
For a preimage of a nonzero torsion point the degree-$\ell^2$
term uniquely dominates once $v(T)<u_1$, and $v(T)\ge u_1$ cannot
map to a point of valuation at most $u_1$. This gives the recursion.

Let $\psi_s$ be the quotient by the subgroup of order $\ell^s$
in the chosen cyclic kernel. Its special formal degree is $\ell^s$.
By Weierstrass preparation, the valuation of its linear coefficient
is the sum of the valuations of the nonzero kernel parameters:
\[
 v(d\psi_s)=\sum_{j=1}^s\vphi(\ell^j)u_j
          =\sum_{j=1}^s\frac1{\ell^{j-1}(\ell+1)} .
\]
Indeed the prepared polynomial has all the kernel points as roots,
and the remaining power series is a unit. Subtracting the value
at $s=t-1$ gives $v(d\phi)=1/d_t$ for the final degree-$\ell$
map $\phi$ to $E'$. Its dual has $v(d\phi^\vee)=1-1/d_t$.

On $E'$ factor $[\ell]=\phi\circ\phi^\vee$. The coefficient of
$T^\ell$ from the outer linear term has valuation $1/d_t$ because
$\phi^\vee$ reduces to formal degree $\ell$. Every other contribution
contains at least two coefficients of $\phi^\vee$ in degrees
$1,\ldots,\ell-1$. They are divisible by $d\phi^\vee$: differentiate
the formal map using invariant differentials and divide by the
degree, a unit in that range. Since $2(1-1/d_t)>1/d_t$, the
coefficient of $T^\ell$ in $[\ell]$ on $E'$ has valuation exactly
$1/d_t$.

This valuation is independent of the integral parameter. In degrees
below $\ell$ the coefficients of $[\ell]$ are divisible by $\ell$,
by the invariant differential argument. Modulo $\ell$ a parameter
change therefore multiplies the degree-$\ell$ coefficient by a unit.
We may thus use the integral coordinate of a marked Legendre model.
Its multiplication coefficients are integral
functions of the parameter with only $2$, the parameter and its
complement inverted. On the unramified supersingular target the
coefficient in degree $\ell$ has valuation at least one. Congruence
of the parameters to depth greater than $1/d_t$ is therefore
impossible. This proves the upper bound, including at $\ell=3$.
\end{proof}

\subsection{Summing all cyclic lengths}

Write $q=\ell^b q_0$, $\ell\nmid q_0$. Form the $q_0$ quotient
first. The remaining subgroups are obtained by removing full scalar
torsion and taking cyclic quotients of lengths
$t=b,b-2,\ldots\ge0$, each length once with all its subgroups.
At a positive length the $d_t$ branches contribute in total $w_1$
for each parent whose twist matches the target, by \eqref{leglength}
and Lemma~\ref{cyclic}. Two twists return the supersingular class,
as is seen by factoring $[\ell]$ through the second relative
Frobenius. Thus the sum over parents for a positive length is
$r_1(q_0)/2$ for even $t$ and $r_1(\ell q_0)/2$ for odd $t$.
In the latter case the purely inseparable map of degree $\ell$
after the \'etale quotient is unique up to target isomorphism.

On the other hand, the two terms of the norm in
\eqref{inertbasis} have opposite valuation parities at $\ell$
whenever both are nonzero. If $b=2u$, division by $\ell^u$
gives
\[
 r_a(q)=r_{\max(1,a-u)}(q_0),\qquad
 c_{ij}(q)=c_{ij}(q_0).
\]
Indeed both coefficients are divisible by $\ell^u$, and the new
antilinear coefficient must be divisible by
$\ell^{\max(0,a-1-u)}$. This is the only changed condition since
$\ell$ is a unit at the fixed split primes and modulo $\delta$.
If $b=2u+1$, the same division leaves norm valuation one. The
antilinear coefficient must then be a unit at $\ell$, giving
$r_a(q)=r_1(\ell q_0)$ for $a\le u+1$ and zero later, and
$c_{ij}(q)=0$.

For even $b$ there are $u$ positive lengths and a length zero,
to which \eqref{etale} applies. The sum of the depth differences
has $u$ extra copies of $r_1(q_0)-r_\infty(q_0)$, whereas the
positive lengths contribute $u r_1(q_0)/2$ after division by two.
For odd $b$ there are $u+1$ positive lengths. Combining the counts
gives at every nonsplit prime
\begin{equation}\label{nonsplit}
 L_\ell(q)=\frac{1}{2e_\ell}\sum_{a\ge1}\big(r_a(q)-r_\infty(q)\big)
       +c_{ij}(q)\left(\frac{v_\ell(q)}2-h_{\ell,j}\right).
\end{equation}
This includes seven by \eqref{etale}, since $7\nmid q$.

\section{Ordinary reduction and the exact return term}\label{ordinary}

We treat the split primes in \eqref{finite}, including the split
part of $q$. An elementary count with both connected and \'etale
coordinates will give the same coefficient $v_\ell(q)/2$ as in
\eqref{nonsplit}.

\subsection{Which parents can contribute?}

At split $\ell$ the reduction is ordinary and its geometric
endomorphism algebra is $K$. The CM order specializes optimally
away from $\ell$ \cite[Proposition~2.2]{LV}. Thus any contact forces
the two conductor valuations to agree away from $\ell$. Since
$q$ is good and the two source conductors differ at two or more
primes, this excludes $i\ne j$. For $i=j$ write $F=F_i$,
$b=v_\ell(q)$ and $q_0=q/\ell^b$. In a contact, the degree-$q_0$
parent $E$ already has order $\OO_F$. Indeed its local order at
$\ell$ is unchanged from the source and all its orders away from
$\ell$ are those of the output.

We will use the injectivity of reduction on classes of a fixed
order $\OO_F$ when $\ell$ splits and $\ell\nmid F$. For two such
curves with equal reduction choose a prime-to-$\ell$ isogeny
between them, using an invertible ideal in the corresponding
class prime to $F\ell$. Composing its reduction with an identification
gives an endomorphism of the reduced source. It lifts to the
source since the ordinary endomorphism algebra is $K$ and the
specialized order is optimal also at $\ell$. The two kernels agree
by \'etale specialization. Their characteristic-zero quotients are
therefore isomorphic.

If $\ell\nmid q$, only the outputs in $\Hcal_q^0 x_i$ can contribute.
Their contacts for distinct generic classes are possible only at
$\ell\mid F$, by this injectivity. Averaging and summing with
$\log\ell$ gives exactly the last sum of \eqref{diag}. This treatment
includes $\ell=2$, which never divides a good index.

\subsection{Contact of a cyclic line at a split divisor of the degree}

Now $\ell\mid q$, so $\ell\nmid 2F$. The parent $E$ and the target
have good models over $W$ as prime-to-$\ell$ quotients of $E_0$.
On $E[\ell^\infty]$ use the two idempotents of
$\OO_F\otimes\Z_\ell=\Z_\ell\oplus\Z_\ell$, taking the connected
coordinate first and the \'etale coordinate second on reduction.
These factors extend over the base, by the CM action. At level
$\ell^s$ each generic factor is cyclic of order $\ell^s$.

Remove a full scalar kernel of order $\ell^{2m}$ from the
$\ell$-part, leaving a cyclic line of length $s=b-2m$ on $E$
via $[\ell^m]$. For $s>0$ a primitive generator
$P=(x,y)\bmod\ell^s$ determines
\[
 t=s-\min(s,v_\ell(xy)).
\]
Set $t=0$ for $s=0$. Stability under $\OO_F$ is equivalent to
$t=0$, since a primitive pair has a unit coordinate. The stable
outputs are of order $\OO_F$ and make no contribution after
omitting generic returns, by injectivity of reduction.

\begin{lemma}\label{splitcontact}
If $t>0$ and the quotient by this line meets the fixed target on
reduction, its $\jj$-difference from the target has valuation
$1/\vphi(\ell^t)$.
\end{lemma}

\begin{proof}
The Galois action over the unramified base is diagonal by units in
the two coordinates. Normalizing a unit coordinate to one, the
other has valuation $s-t$. Its orbit has at most $\vphi(\ell^t)$
possibilities. This gives the lower bound for any positive
valuation of the difference. The output cannot be generically
equal to the target since its kernel is unstable.

Let $h$ denote the valuation in question. There is exactly one
matching of ordered Legendre parameters on reduction, since the
ordinary endomorphism algebra $K$ has only the units $\pm1$ in
its maximal order. By \eqref{leglength} this match has valuation
$h$. Hence over a common finite extension the output and target
are isomorphic modulo the ideal of elements of valuation at
least $h$.

Choose $u\in\OO_F$ with split eigenvalues whose difference is a
unit at $\ell$. Write $\phi$ for the cyclic quotient map.
The image $\phi(uP)$ has exact order $\ell^t$: modulo the line
generated by $P$, its order is that of the determinant of $P,uP$,
which is $xy$ times a unit. On reduction transport $u$ via $\phi$
and the identification with the fixed target. The resulting
rational endomorphism belongs to the target's original $\OO_F$,
since the induced field isomorphism on $K$ preserves that order.
It therefore lifts on the fixed target. By rigidity the compositions
on the two sides of $\phi$ agree modulo the same ideal, since
they agree on the special fiber. Applying them to $P$ shows that
$\phi(uP)$ is a formal point of valuation at least $h$.

A nonzero formal point of order $\ell^t$ has valuation at most
$1/\vphi(\ell^t)$. In fact the coefficients in degrees less
than $\ell$ of $[\ell]$ are divisible by $\ell$, by the
invariant differential. Above $1/(\ell-1)$ the linear term
uniquely dominates, and iteration cannot give zero. At or below
that level multiplication by $\ell$ increases the valuation by
a factor of at least $\ell$ if the image is nonzero. Induction
proves the assertion and gives the upper bound for $h$.
\end{proof}

\subsection{Organizing all lines by their stable companion}

A subgroup of order $\ell^b$ on the special ordinary curve is
determined by the exponents $(u,v)$ of its connected and \'etale
orders, $u+v=b$. Over the perfect residue field it is the product
of its connected part and its reduced subgroup, each unique of its
order. There is a unique stable generic subgroup specializing to
this one, obtained by taking the two coordinate subgroups of orders
$\ell^u,\ell^v$. Call it the companion. An output meets the target
on reduction exactly when the companion returns there in
characteristic zero, by the injectivity proved above.

For the line described above let $r=\min(s,v_\ell(y))$, with
$r=0$ at $s=0$. Then
\begin{equation}\label{uv}
 u=m+r,\qquad v=m+s-r .
\end{equation}
Indeed the \'etale coordinate of the cyclic generator specializes
to a point of order $\ell^{s-r}$ and the removed full subgroup
contributes $m$ to each exponent. Equivalently, the \'etale image
of the full inverse image under $[\ell^m]$ has order $\ell^{m+s-r}$.
The closure is finite flat, so every geometric special point of
the kernel is obtained by specialization after extending the base.

Fix a returning companion $(u,v)$ over one parent.
For each $0\le m<\min(u,v)$ we have $0<r=u-m<s$.
Normalize $x=1$. There are $\vphi(\ell^{v-m})$ choices of $y$,
all with $t=v-m$. Their total valuation is one by
Lemma~\ref{splitcontact}. At $m=\min(u,v)$, if $u<v$ then $r=0$,
so normalize $y=1$. For each $1\le t\le v-u$ there are
$\vphi(\ell^t)$ unstable choices of $x$, again giving one per $t$.
If $u\ge v$ this last value of $m$ gives only the stable kernel.
In total the contribution of this companion is
\[
 \min(u,v)+\max(0,v-u)=v .
\]
The companions over all parents are exactly the $c_{ii}(q)$ generic
returns, since a returning kernel is stable. On a degree-$q$
endomorphism, duality acts as conjugation in $K$ and exchanges $u,v$.
The two choices of target isomorphism differ by sign and induce the
same dual kernel. Consequently for every embedding
\begin{equation}\label{split}
 L_\ell(q)=\frac{v_\ell(q)}2 c_{ii}(q)
           \qquad(\ell\mid q,\ \chi(\ell)=1).
\end{equation}

\begin{proof}[Proof of Theorem~\ref{arith}]
Insert \eqref{nonsplit} into \eqref{finite}. The depth term is
$B_{ij}(q)$ by Proposition~\ref{exactdepth} and the automorphism
correction is $-c_{ij}(q)B_{jj}(1)$ by \eqref{wa}. A cross term
has no generic return and no split contact. On the diagonal
\eqref{split} completes the logarithm of $q$, and the remaining
split places give \eqref{fixed} summed over the distinct-from-target
outputs of the original order, with multiplicity. This proves
\eqref{cross}--\eqref{diag}. The stated error follows from
\eqref{generic} and the bound on $\#\Hcal_q^0 x_i$.
\end{proof}

\section{Iteration, cost and the prime interval}\label{iteration}

\subsection{A finite initial table}

\begin{main}[Iteration]\label{repeat}
Fix one row of the table in Section~\ref{intro}. For each fixed
$f$, separating pair and cutoff, a sufficiently accurate fixed
finite table of the good eigenvalues suffices, together with
\eqref{table}, to construct $g_{\rm out}$ satisfying
\begin{equation}\label{accuracy}
 \left(\sum_{n\le X}|g_{\rm out}(n)-\lambda_f(n)|^2\right)^{1/2}
 \le X^{-A}
\end{equation}
for any fixed $A>0$ and all sufficiently large $X$. For any
$\nu_0>0$ the arithmetic indices needed are
\begin{equation}\label{cost}
 \ll X^{1+(k+2\gamma)(A+1/2)/\gamma+\nu_0}.
\end{equation}
If only good outputs are requested, the assertion holds using
$B$ alone. The number of applications of \eqref{output} is
$O(\log\log X)$.
\end{main}

\begin{proof}
Use $X'\le R^{9/5}$ at an individual step. Under
$\eta\le R^{-1/3}$, Theorem~\ref{stable} yields
\begin{equation}\label{step}
 \|\Tcal g-\lambda_f\|_{[X']}\le\tfrac12 R^{-3/5}
\end{equation}
for sufficiently large $R$, since $\min(\gamma,k/3)>3/5$ in
each row. Even after rounding by at most $\tfrac12 R^{-3/5}$ per
label the next error is at most $(X')^{-1/3}$. The threshold here
uses only the fixed data.

Choose $\rho>(A+1/2)/\gamma$ sufficiently close to that value
that $\rho(k+2\gamma)<(k+2\gamma)(A+1/2)/\gamma+\nu_0$.
Start with the final input length $R_J=\lceil X^\rho\rceil$ and
work backwards by $R_{i-1}=\lceil R_i^{5/9}\rceil$ until first
reaching a length $R_0\le U^2$, with $U$ a fixed large integer
above the threshold of \eqref{step}. Then $R_0\ge U$ for large
$X$, and $J=O(\log\log X)$ by the recursion for the logarithms.
An initial table through $U^2$ with absolute errors at most
$U^{-2}$ suffices. At every intermediate step keep just the good
outputs and apply \eqref{step} to reach the next length. This
maintains input error $\le R_i^{-1/3}$ throughout.

At the last step $X\le R_J^{9/5}$. Use the sharper
\eqref{error} to obtain total error
$\ll_\eps \sqrt X R_J^{-\gamma+\eps}$ since $k/3>\gamma$.
This is $o(X^{-A})$ for small enough $\eps$. Here and at earlier
steps an absolute numerical error per output of at most
$(X'R^k S^2)^{-3}$ is harmless. The final maximum index is at
most $X R_J^{k+2\gamma}$. Earlier maxima are
$\ll R_J^{1+(5/9)(k+2\gamma)}$, which is smaller since
$k+2\gamma\ge13/4$. This proves \eqref{cost}.
\end{proof}

The fixed table assertion is nonuniform. No explicit size of $U$,
test for the adequacy of a proposed table or method of obtaining
the separating sources from the labels is claimed. Alternatively,
for any $\alpha>0$ one can stop the backwards recursion after a
fixed number of steps with $\rho(5/9)^J<\alpha$ and use exact
good input through $X^\alpha$. Each step has degree $k+2$ before
division. This is not a bound on the degree after substituting
all preceding rational expressions.

\subsection{Computing the norm table}

For the good-index construction the leading powers of $X$ in
\eqref{cost} are $18/5+26A/5$ in the quartic case and $4+6A$
in the quintic case. We give the bit cost in terms of the much
larger table length $Y$. We make no comparable cost assertion
for evaluating the modular polynomials in \eqref{leading} at
excluded indices.

\begin{prop}\label{fast}
Fix the source lattices and use for $u$ the function
$\exp(-1/((v-5/8)(7/8-v)))$ on $5/8<v<7/8$, zero elsewhere.
For a step as in Theorem~\ref{repeat} using $B$ on good indices,
with $O(\log Y)$-bit dyadic input per label, absolute error
at most $Y^{-3}$ per output relative to \eqref{output} is attainable
in $Y^{1+o(1)}$ bit operations, allowing polylogarithmic cost for
random access.
\end{prop}

\begin{proof}
For each residue $a\in\OO/M\OO$ define
\[
 \Theta_a(v)=\#\{A\in\OO:A\equiv a\bmod M,\ \N A=v\},\qquad
 L_{ij,a}(h)=\tfrac12(1+\one_{7\mid h})Q_*(h)W_{ij}(a,h)
\]
for $v\ge0$, $h\ge1$, and put $L_{ij,a}(0)=0$. Then
\begin{equation}\label{convolution}
 B_{ij}(q)=\sum_a(\Theta_a*L_{ij,a})(C_{ij}q)
\end{equation}
with ordinary additive convolution. All count tables through
$\max C_{ij}Y$ require $O(Y)$ lattice points by positivity of the
binary norm. The number of residue classes is fixed. At each $h$
the fixed-prime tests use $(\log(2Y))^{O(1)}$ trials with integers
of $O(\log(2Y))$ bits. Sieve the divisor sums in \eqref{Q}.

Round $L_{ij,a}$ to absolute error at most $Y^{-25}$ at a common
dyadic precision. The logarithms of integers can be computed by
range reduction and a convergent power series with $O(\log Y)$
guard bits. There are $O(Y)$ counts in total, so each convolution
error is $O(Y^{-24})$. For exact convolution of the rounded arrays
separate signs and pack coefficients as digits in an integer.
A power-of-two base larger than the sum of the counts times the
largest scaled entry ensures no carries. Each digit has $O(\log Y)$
bits, since $|Q_*(h)|\le\tau(h)\log(2h)$, so fast integer
multiplication \cite{HvH} gives $Y^{1+o(1)}$ bit operations for all
the convolutions.

In particular $|B(q)|\le Y^{1+o(1)}$. Obtain $b(q)$ and the
$\beta_V(n)$ to absolute errors $\le Y^{-20}$ with
$O(\log Y)$-bit precision, increasing the fixed constant if
necessary. For the bump, replace the exponential by zero below
exponent $-40\log Y$ and use range reduction otherwise.
All $\beta_V(n)$ are bounded by the input hypothesis.
The input tuples in \eqref{expand} number at most $N$ and
the contraction choices per tuple are $Y^{o(1)}$ by the divisor
bound. Precompute divisor lists through $Y$ by sieving. One may
even process each tuple against every output, using at most
$Y^{1+o(1)}$ summands in total. The fixed-length dyadic products
and sums can be accumulated exactly in $O(\log Y)$ bits. The
input to the final division then has absolute error at most
$Y^{-18+o(1)}$ in each entry. Since $-P_g(1)\asymp1$ and
$|P_g(n)|\le Y^{2+o(1)}$, division and rounding to the stated
accuracy are sufficient.
\end{proof}

\subsection{What the error estimate buys on primes}

For example use exact good input, $k=3$ and
$R=\lceil X^{2/3}\rceil$. For bounded $w$, put
$a(p)=w(p/X)\lambda_f(p)\log p$ and
$b_X(p)=w(p/X)\Tcal g(p)\log p$ for $X/2<p\le X$. Then
\[
 \|a-b_X\|_2\ll_{\eps,w} X^\eps,\qquad
 \sup_{I,\,t\in\R}
 \left|\sum_{p\in I}(a(p)-b_X(p))p^{it}\right|
             \ll_{\eps,w} X^{1/2+\eps},
\]
where $I$ ranges over subintervals of $(X/2,X]$. These follow
from \eqref{error} and Cauchy--Schwarz. The same estimate holds
for the quartic choice $R=\lceil X^{4/5}\rceil$ with a smaller
arithmetic table. To bound a prime sum at this scale one still
has to prove cancellation in the recovered vector $b_X$ itself.
The intersection formula and stability estimates alone imply
no new zero-free strip.

\end{document}